\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={A Sharp Pólya Inequality for Stretched Planar Domains}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\title[A sharp Pólya inequality for stretched planar domains]{A Sharp Pólya Inequality for Stretched Planar Domains}
\author{Luca Blanchi}
\date{December 20, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
We prove that every sufficiently anisotropic linear image of a bounded planar Lipschitz domain with piecewise $C^1$ boundary satisfies Pólya's conjecture for Dirichlet eigenvalues. The domain may have holes, and the required degree of anisotropy is independent of the direction of stretching and the eigenvalue index.

More precisely, we establish the sharp asymptotic inequality
\[
 |D|\lambda_j\ge 4\pi j+(\beta_*-o(1))\frac{|D|}{W}\sqrt{\lambda_j},
\]
where $D$ is the stretched domain, $W$ is the essential supremum of the transverse interval lengths and $\beta_*=1.524031\ldots$. We determine the optimal asymptotic constant for each direction and characterize equality. The proof combines Dirichlet--Neumann bracketing with boundary transport and yields a sharp one-sided estimate for the second term in Weyl's law.
\end{abstract}
\maketitle

\section{Introduction}

How much does stretching a domain improve Pólya's inequality? Consider a rectangle of length $t$ and width one. Below the second transverse mode its Dirichlet eigenvalues are $\pi^2(1+j^2/t^2)$. Writing $r=\sqrt{\lambda_j}/\pi$, we obtain
\[
 \frac{t\lambda_j-4\pi j}{t\sqrt{\lambda_j}}
 =\pi r-4\sqrt{1-r^{-2}},\qquad 1<r<2.
\]
We show that the minimum of this expression gives the sharp asymptotic lower bound for arbitrary stretched domains in the plane, once lengths are measured in units of the longest transverse interval. The domain may have holes.

Let $\Omega$ be a bounded connected Lipschitz domain in the plane whose boundary consists of finitely many disjoint Jordan curves, each made up of finitely many regular $C^1$ arcs. Write $A=|\Omega|$. For a unit vector $e$ let $O_e$ be the rotation taking $e$ to the first coordinate vector and set
\[
 D=D_{t,e}=\operatorname{diag}(t,1)O_e\Omega,\qquad t\ge1.
\]
For almost every $x$ the vertical section of $O_e\Omega$ consists of $m_e(x)$ intervals of lengths $w_i=w_{e,i}(x)$. Put $W_e=\operatorname*{ess\,sup}_x\max_i w_i$, taking the maximum to be zero on empty sections. Let $\lambda_j(D)$ be the Dirichlet eigenvalues in nondecreasing order with multiplicities, starting at $j=1$.

\begin{theorem}\label{main}
Let $r_*>1$ solve $r_*^4(r_*^2-1)=16/\pi^2$ and put
\[
 \beta_*=\pi r_*-4\sqrt{1-r_*^{-2}}=1.524031233375\ldots .
\]
For every $\eta>0$, all $t\ge t_0(\Omega,\eta)$, all $e$ and all $j\ge1$,
\begin{equation}\label{polya}
 |D|\lambda_j(D)\ge 4\pi j+
 (\beta_*-\eta)\frac{|D|}{W_e}\sqrt{\lambda_j(D)}.
\end{equation}
For each fixed $e$ the optimal asymptotic coefficient
\[
 \beta_e=\lim_{t\to\infty}\inf_{j\ge1}
 \frac{W_e(|D|\lambda_j(D)-4\pi j)}{|D|\sqrt{\lambda_j(D)}}
\]
exists and satisfies
\begin{equation}\label{stability}
 \beta_e-\beta_*\ge\frac{\beta_*}{A}
 \int_{\mathbb R}\sum_i w_i(1-w_i/W_e)\,dx .
\end{equation}
We have $\beta_e=\beta_*$ precisely when almost every nonempty section consists of intervals of length $W_e$.
\end{theorem}

Thus even a strip between two translates of a nonconstant graph can attain the same limiting coefficient as a rectangle. By singular value decomposition and invariance under similarities, every invertible linear image of $\Omega$ with sufficiently large singular value ratio satisfies the strict form of the Dirichlet inequality $|D|\lambda_j(D)>4\pi j$ of Pólya \cite{polya}.

Tang and Wang \cite[Theorem 1.2]{tw} proved the strict inequality for every bounded simply connected planar domain. Their Remark 1.4, using Jiang and Lin \cite{jl}, also allows sufficiently small holes in a smooth simply connected domain. Stretching preserves the relative area of each hole. He and Wang \cite{hw} studied thin Cartesian products, and Liu and Zhang \cite{lz} proved both Pólya inequalities for thin neighbourhoods of a fixed polygonal graph. Here the transverse intervals may vary, split and merge, and a single threshold works in every direction.

\subsection{The counting function}
Write $N_D(k^2)=\#\{j:\lambda_j(D)\le k^2\}$ and
\[
 R_D(k)=\frac{|D|k^2}{4\pi}-N_D(k^2),\qquad P_{t,e}=|\partial D|.
\]
Replacing the longitudinal mode count by its continuous approximation in each transverse interval gives the profile
\begin{equation}\label{profile}
 \Phi_e(k)=\frac1\pi\int_{\mathbb R}\sum_i\sum_{n\ge1}
 \sqrt{(k^2-\pi^2 n^2/w_i^2)_+}\,dx ,
\end{equation}
where $u_+=\max(u,0)$. For collapsing convex sets the corresponding partially semiclassical limit is studied by Frank and Larson \cite[Theorem 1.8]{fl}. Here we need an error smaller than the boundary term even when $k$ grows with $t$.

\begin{theorem}\label{count}
As $t\to\infty$, uniformly in $e$ and $k>0$,
\begin{equation}\label{upper}
 N_D(k^2)\le t\Phi_e(k)+o(tk).
\end{equation}
If $k/t\to0$, then $N_D(k^2)=t\Phi_e(k)+o(tk)$ uniformly in $e$. In particular, as $\min(t,k)\to\infty$,
\begin{equation}\label{weyl}
 \liminf \frac{4\pi R_D(k)}{P_{t,e}k}\ge1
\end{equation}
along every sequence of directions, with convergence to one if $k/t\to0$.
\end{theorem}

For $k=o(t)$, bracketing between rectangles suffices. For larger $k$, even small changes in area can obscure the boundary term. We then straighten the walls only in short collars around a family of cuts. A small increase in energy limits the cost of each cut to $O(k)$ eigenvalues. On the long pieces between cuts we use Baur's formula \cite{baur} for the Weyl remainder. Following a family of orthogonal vectors through several circuits of the boundary gives the coefficient in \eqref{weyl}. Section~\ref{sharp} deduces Theorem~\ref{main} and a formula for $\beta_e$ from Theorem~\ref{count}.

\section{Transverse intervals}\label{slices}

For a finite union $S$ of disjoint open intervals of lengths $w_i$, let $F_k(S)$ be the integrand in \eqref{profile}, including $1/\pi$. Thus
\begin{equation}\label{deficit}
 F_k(S)=\frac{k^2|S|}{4\pi}-\frac{k}{\pi}\sum_i d(kw_i/\pi),
 \qquad d(r)=\frac{\pi r}{4}-\sum_{1\le n\le r}\sqrt{1-n^2/r^2}.
\end{equation}
Set $d(0)=0$. This continuous function satisfies $0\le d<1$ and $d(r)\to1/2$ as $r\to\infty$. Indeed, integrating the step function $\lfloor ru\rfloor$ against the negative derivative of $\sqrt{1-u^2}$ gives
\[
 d(r)=\int_0^1\{ru\}\frac{u\,du}{\sqrt{1-u^2}},
\]
where braces denote fractional part. The weight has integral one. The averaging assertion follows first for interval indicators by counting periods and then for all $L^1$ weights by approximation.

Let $H=\operatorname{diam}\Omega$. A fixed interior disk bounds $W_e$ away from zero and $W_e\le H$. The Dirichlet inequality on each interval, integrated over the sections, gives
\begin{equation}\label{poincare}
 \lambda_1(D)\ge\pi^2/W_e^2.
\end{equation}
Both counts in \eqref{upper} vanish for $k<\pi/H$. If $\tau$ is the unit boundary tangent, the one-dimensional area formula gives
\begin{equation}\label{perimeter}
 2\int_{\mathbb R}m_e(x)\,dx
 =\int_{\partial\Omega}|\tau\cdot e|\,ds
 =P_{t,e}/t+O_\Omega(t^{-1}).
\end{equation}
Indeed, each transverse crossing is an interval endpoint and stretching changes the length element to $\sqrt{t^2(\tau\cdot e)^2+1-(\tau\cdot e)^2}\,ds$. The middle integral is continuous in $e$ and bounded below by the projection estimate for the interior disk.

\subsection{Regular sections}
For uniformity it suffices to work along arbitrary sequences $t\to\infty$ on which the direction converges to $e_0$. We continue to write $e$ for the varying direction. Fix $\epsilon>0$. There is a finite union $G$ of disjoint compact intervals of positive length such that for all large $t$
\begin{equation}\label{bad}
 \int_{\mathbb R\setminus G}m_e(x)\,dx<\epsilon.
\end{equation}
Over a neighbourhood of each interval the boundary of $O_e\Omega$ consists of a fixed number of $C^1$ graphs with bounded slopes and positive separation, uniformly along the sequence. We can require that each hole meet a vertical line through the interior of one of these intervals.

To see this, exclude the corner projections and the critical values of the horizontal coordinate on each boundary arc for $e_0$. This compact set has measure zero by the one-dimensional Sard theorem. At every remaining abscissa there are finitely many crossings by compactness, and transversality gives the graph description locally for nearby directions. Choose a regular line through each hole and cover all but less than $\epsilon/2$ of the integral of $m_{e_0}$ by finitely many compact intervals of regular values including these lines in their interiors. The integral over $G$ is unchanged for nearby directions, so \eqref{perimeter} gives \eqref{bad}.

In particular, as $k\to\infty$ the integral of $\sum_i d(kw_i/\pi)$ differs from $\frac12\int m_e$ by $o(1)$ uniformly in $e$. On $G$ all widths are bounded below, and the error off $G$ is at most $\epsilon$. Consequently
\begin{equation}\label{asym}
 t\Phi_e(k)=\frac{tAk^2}{4\pi}-\frac{P_{t,e}k}{4\pi}+o(tk)
 \qquad(\min(t,k)\to\infty).
\end{equation}

\section{Bracketing for sublinear frequencies}\label{bracket}

Suppose $k\ge\pi/H$ and $k/t\to0$. Divide the stretched axis into intervals $J$ of length $\ell=\sqrt{t/k}$, with a common translation to be chosen. Then $\ell\to\infty$, $\ell/t\to0$ and $k\ell/t\to0$. We use only slabs meeting $D$ and choose all grid faces transverse to the boundary, as holds for almost every translation.

Write $S(s)$ for the vertical section of $D$ at $s$. In each slab let $B_J$ be the vertical projection of the boundary in $\overline J\times\mathbb R$. It is a union of at most $b_J$ compact intervals, where $b_J$ counts the connected components of the portion of the boundary in the closed slab. Since stretching leaves vertical variation unchanged,
\begin{equation}\label{variation}
 \sum_J |B_J|\le |\partial\Omega|.
\end{equation}
For a regular $s_0\in J$ set
\[
 S_J^-=S(s_0)\setminus B_J,\qquad
 S_J^+=\operatorname{int}\big(\overline{S(s_0)}\cup B_J\big).
\]
Outside $B_J$ membership in $S(s)$ is constant throughout the slab. Since the sections are open and the endpoints at $s_0$ belong to $B_J$, we have
\[
 S_J^-\subset S(s)\subset S_J^+,\qquad |S_J^+\setminus S_J^-|\le |B_J|.
\]

Use Dirichlet conditions on the inner rectangles $J\times S_J^-$ and free ends on the outer rectangles $J\times S_J^+$, keeping Dirichlet conditions on their horizontal walls. For the upper comparison, extend functions in $H^1_0(D)$ by zero and restrict to the outer rectangles. This preserves the sums of squared norms and energies. The horizontal traces vanish, first for compactly supported smooth functions in $D$ and then by closure. For the lower comparison extend by zero from the inner rectangles. Thus min--max gives
\begin{equation}\label{bracketing}
 \sum_J\ell F_k(S_J^-)-E\le N_D(k^2)\le\sum_J\ell F_k(S_J^+)+E,
 \qquad E=O_\Omega(k(t/\ell+1)).
\end{equation}
Indeed, for each transverse mode through $k^2$ the longitudinal count differs from its continuous value by at most one, including the longitudinal zero mode for free ends. There are at most $kH/\pi$ transverse modes per slab on either side.

It suffices to bound the difference of the two sums, since they bracket $t\Phi_e(k)$ by transverse Dirichlet monotonicity. By \eqref{variation} the area terms in \eqref{deficit} differ in total by $O_\Omega(k^2\ell)=o(tk)$. On a slab with $\overline J\subset tG$ the projections of distinct boundary graphs are disjoint for large $t$. Inner and outer intervals correspond in pairs and their lengths differ by $O_G(\ell/t)$. The corresponding $d$ values differ uniformly by $o(1)$, by continuity for bounded $k$ and by the limit at infinity for $k\to\infty$. These slabs therefore contribute $o(tk)$ in the deficit terms.

On each remaining slab $S_J^-$ has at most $b_J$ components, since it is a union of bounded gaps of $B_J$. The deficit contribution to the upper sum minus the lower is thus at most $k\ell b_J/\pi$. We claim that the translation can be chosen so that
\[
 \sum_{\overline J\not\subset tG} b_J
 \le 4(t/\ell)(\epsilon+o(1))+O_\Omega(1).
\]
Indeed, both faces of any such slab lie outside $tG$ or within $\ell$ of one of its endpoints. In original coordinates let $E_t$ be this enlarged exceptional set. Then $\int_{E_t} m_e\le\epsilon+o(1)$ by \eqref{bad} and regularity near the endpoints. Averaging over translations in $[0,\ell)$ gives $(2t/\ell)\int_{E_t}m_e$ crossings on grid faces in $tE_t$. Choose a regular translation with at most twice this mean. Each arc has two ends and each crossing serves at most two arcs, apart from whole boundary components counted separately. This proves the claim.

The normalized difference in \eqref{bracketing} has limsup at most $4\epsilon/\pi$. Letting $\epsilon$ decrease to zero proves the two-sided assertion of Theorem~\ref{count}.

\section{The cost of a Dirichlet cut}\label{cuts}

At high frequencies we need only an upper bound on the count. Inserting a Dirichlet cut lowers the count, so we must estimate the loss. We give the comparison for $k\ge\sqrt t$ with
\[
 h=\frac{\log^2(tk)}{k},\qquad \delta=(tk)^{-4},\qquad q=\sqrt{k^2+\delta}.
\]
In this range $h=o(1)$ uniformly.

\begin{lemma}\label{cut}
Let $U$ be a bounded Lipschitz domain containing finitely many rectangular collars with disjoint closures $(-h,h)\times(0,b)$ in local orthonormal coordinates, with $s$ along the first coordinate and $y=0,b$ on $\partial U$. The widths $b$ lie in a fixed compact subinterval of $(0,\infty)$. Let $U'$ be obtained by cutting each collar at $s=0$. For all sufficiently large $t$,
\[
 N_U(k^2)\le N_{U'}(q^2)+\sum_{\text{collars}}\lfloor 2kb/\pi\rfloor .
\]
\end{lemma}

\begin{proof}
On the spectral subspace through $k^2$ impose, in each collar, vanishing of the first $M=\lfloor2kb/\pi\rfloor$ transverse sine coefficients at the cut. Keep these modes unchanged. For $n>M$ write
\[
 K=\sqrt{(n\pi/b)^2-k^2},\qquad H_1=\sqrt{K^2-\delta}.
\]
With values $a,c$ at the two mouths, the minimum of $\int_{-h}^h(|u'|^2+K^2|u|^2)\,ds$ is
\[
 \frac K2\big(\tanh(Kh)|a+c|^2+\coth(Kh)|a-c|^2\big)
 \ge K\tanh(Kh)(|a|^2+|c|^2),
\]
by solving $u''=K^2u$ in even and odd parts. Replace this coefficient by the minimizers at energy $q^2$ on the two halves, zero at the cut and unchanged at the mouths. Their total shifted energy is
$H_1\coth(H_1 h)(|a|^2+|c|^2)$.

This does not exceed the old energy. Indeed $K\ge\sqrt3\,k$, $H_1\ge K/2$ and $K-H_1\ge\delta/(2K)$. The two hyperbolic corrections are together $O(Ke^{-Kh})$, and $K^2e^{-Kh}=o(\delta)$ uniformly, by monotonicity for $Kh>2$ and $kh=\log^2(tk)$.

The new series converges in $H^1$ since on these modes the shifted form controls the full gradient and the squared norm. The mouth traces match and both cut traces vanish, giving a function in $H^1_0(U')$ by gluing. Near a cut the zero-trace criterion applies on each half-rectangle separately, including at the corners. The form shifted by $q^2$ is nonpositive on the image. A vector in the kernel could have only high modes supported in the collars, on which the original shifted form is strictly positive off zero. Thus the map is injective. The imposed conditions cost at most $\sum M$ dimensions, proving the lemma.
\end{proof}

\section{Boundary transport at high frequencies}\label{transport}

The following estimate is uniform as the shape and the frequency vary together. Its coefficient accounts for the two long sides of a rectangle.

\begin{lemma}\label{packet}
For every $\eta>0$ and every sufficiently large fixed $L$, let $P$ run through a sequence of rectifiable Jordan domains. In positive cyclic order their boundaries consist of four arcs of lengths tending to $L,1,L,1$, separated by connectors of total length tending to zero. On each arc the unit tangent converges in essential supremum to the corresponding oriented side direction of an $L$ by $1$ rectangle. Then along every sequence $q\to\infty$,
\[
 \liminf\frac{R_P(q)}{Lq}\ge\frac1{2\pi}-\eta.
\]
\end{lemma}

\begin{proof}
\emph{The phase sum.}
On $\ell^2(\mathbb N_0)$ let $Se_n=e_{n+1}$ and put
\[
 H=(S+S^*)/2,\qquad V=i(S-S^*)/2,\qquad Xe_n=(n+1)e_n/q.
\]
Here $H$ denotes an operator only within this proof. In arclength the boundary transport of Tang and Wang \cite{tw} takes the form
\[
 W'=iqH_sW,\qquad W(0)=I,\qquad H_s=a(s)H+b(s)V,
\]
where $(a,b)$ is a fixed orthogonal image of the tangent \cite[(1.4)--(1.5)]{baur}. Rotations of the pair $H,V$ are implemented by diagonal unitary conjugations. We may therefore take the four limiting generators to be $H,\sigma V,-H,-\sigma V$ for $\sigma=\pm1$.

Start at the first long side and let $U$ be the final value of $W$. By Baur \cite[Theorem 1.1]{baur}, with the count including equality,
\begin{equation}\label{phase}
 2\pi R_P(q)=\operatorname{Tr}\Theta,\qquad
 \Theta=\arg_{[0,2\pi)}(U^*)\ge0 .
\end{equation}
The angle is zero on the fixed space. We seek a lower bound for the trace close to $Lq$. We will use about $Lq/\pi$ orthogonal unit vectors, each contributing at least $\pi$ up to an arbitrarily small error. To control the first $M$ Fourier moments of the angle, we track these vectors through $M$ circuits of the boundary.

\emph{Motion along one side.}
Restart $W$ at the identity and rotate the pair so that $a\to1$, $b\to0$ in essential supremum on this arc. Write $B(s)=W(s)^*BW(s)$ and $\dot B=iq[B,H_s]$, so that $B'(s)=W(s)^*\dot B W(s)$. With $P_0$ the projection onto $e_0$, the relation $[S^*,S]=P_0$ gives
\[
 V'(s)=\tfrac q2 a(s)P_0(s),\qquad H'(s)=-\tfrac q2 b(s)P_0(s).
\]
Thus $V'(s)\ge0$ for large $q$. Integrating $-\zeta V'\le H'\le\zeta V'$ with $\zeta=\|b/a\|_\infty$ gives
\begin{equation}\label{slow}
 \|H(s)-H\|\le 2\zeta=o(1).
\end{equation}
No derivative of the tangent is involved.

Write $\{B,C\}=BC+CB$. Direct computation gives
\begin{align*}
 \dot X&=aV-bH,\qquad \dot{(X^2)}=a\{X,V\}-b\{X,H\},\\
 \dot{\{X,V\}}&=2a(I-H^2)-b\{H,V\}.
\end{align*}
In the last identity the endpoint term cancels since $H^2+V^2=I-P_0/2$ and $XP_0=P_0/q$. These identities hold on the domain of $X^2$. Both shifts are bounded in its graph norm, so solving the integral equation there gives invariance of this domain.

Say that unit vectors $\psi$ concentrate at $x$ for $X$ if $\|(X-x)\psi\|\to0$, and similarly for other operators. Suppose they start concentrated for $X,X^2,H,V$ at $x,x^2,c,v$, with $c^2+v^2=1$. The initial concentration for $\{X,V\}$ at $2xv$ follows by moving $X$ past $V$, since $\|[X,V]\|\le1/q$. By \eqref{slow} the concentration for $H$ persists. Also $\|XW(s)\psi\|\le\|X\psi\|+s$, since $\|\dot X\|\le1$, so both anticommutators with $X$ stay bounded on the evolving vectors.

Consequently the derivative of $W^*\{X,V\}W$ applied to $\psi$ is $2v^2\psi+o(1)$ in norm, uniformly almost everywhere on the arc. Integrating once, and then integrating the identity for $X^2$, gives concentrations at the end of a side of limiting length $l$ of
\[
 2v(x+lv)\ \text{for }\{X,V\},\qquad (x+lv)^2\ \text{for }X^2 .
\]
If $y=|x+lv|>0$, then for the final vectors $\varphi$,
\begin{align*}
 \|(X-y)\varphi\|&\le y^{-1}\|(X^2-y^2)\varphi\|,\\
 \|(\{X,V\}-2yV)\varphi\|&\le2\|(X-y)\varphi\|+1/q .
\end{align*}
Thus the position and the two operator concentrations change by the reflection rule
\begin{equation}\label{reflection}
 (x,c,v)\longmapsto (|x+lv|,c,v\,\operatorname{sgn}(x+lv)).
\end{equation}

On a connector the bounds on the derivatives of $X,X^2$ preserve their concentrations. At a positive limiting position the same holds for $H,V$. Choose a smooth cutoff $\chi$ supported away from zero and equal to one near that position. The operators $iq[\chi(X)H,H_s]$ and $iq[\chi(X)V,H_s]$ are uniformly bounded, since $[\chi(X),S]=O(q^{-1})$ by finite differences and $\chi(X)P_0=0$ for large $q$. Integrate over the connector and remove the cutoff at both ends using concentration in $X$ and the same finite difference bound.

\emph{Repeated circuits.}
Return to the original pair $H,V$. Start at $(x,\cos p,-\sin p)$, $0<p<\pi$. The four velocity operators in the limiting frames are $V,-\sigma H,-V,\sigma H$. With one reflection on each long side and none on the short sides, \eqref{reflection} gives the successive positions
\[
 L\sin p-x,\quad L\sin p-x-\sigma\cos p,\quad
 x+\sigma\cos p,\quad x+2\sigma\cos p.
\]
The $H,V$ concentrations return to their initial values. For a fixed integer $M\ge1$ and $0<\gamma<1$ take
\[
 \mathcal G=\{(x,p):0<p<\pi,\ |\cos p|\ge\gamma,\quad
 2M+3<x<L\sin p-(2M+3)\}.
\]
The starting position shifts by at most two per circuit. Hence even on the closure of this set the displayed positions are positive with the indicated reflection pattern for the first $M$ circuits. After $m$ circuits the displacement is $2m\sigma\cos p$. For $1\le m\le M$ its absolute value is at least $2\gamma$, so self-adjointness of $X$ gives
\begin{equation}\label{moments}
 \langle U^m\psi,\psi\rangle=o(1).
\end{equation}
Indeed, the displacement times the overlap is bounded in absolute value by the sum of the initial and final concentration errors for $X$.

Partition the indices into blocks of $B=\lfloor\sqrt q\rfloor$ consecutive integers. On each take the orthonormal Fourier vectors $B^{-1/2}e^{-inp}$, extended by zero, with $p=2\pi j/B$, $0\le j<B$. Let $x$ be the midpoint of the block's positions $(n+1)/q$. Select the family $\mathcal F_q$ corresponding to $\mathcal G$. The initial errors for $X,X^2$ are $O_L(B/q)$ and those for $H,V$ are $O(B^{-1/2})$ from the block ends. The estimate \eqref{moments} holds uniformly on the family, since from any sequence one can extract a subsequence with convergent $(x,p)$ in the closure. The grid spacings are $B/q$ and $2\pi/B$, so
\[
 \#\mathcal F_q=q|\mathcal G|/(2\pi)+o(q).
\]

\emph{Averaging the angles.}
Given $\rho>0$, choose a real trigonometric polynomial $T$ of degree $M$ with
$T(e^{i\theta})\le\theta$ for $0\le\theta<2\pi$ and constant term at least $\pi-\rho$. Indeed, taper the angle linearly to zero on a short final interval, approximate the continuous periodic minorant uniformly, and subtract the approximation error. By functional calculus $\Theta\ge T(U^*)$. By \eqref{moments} and conjugation, each selected vector satisfies
\[
 \langle\Theta\psi,\psi\rangle\ge\pi-\rho-o(1).
\]
Summing over this finite family and using positivity in \eqref{phase} yields
\[
 \liminf\frac{R_P(q)}{Lq}\ge
 \frac{\pi-\rho}{4\pi^2L}|\mathcal G|,\qquad
 |\mathcal G|\ge 2L(1-\gamma)-2\pi(2M+3).
\]
The area bound follows by integrating $L\sin p-2(2M+3)$ over the allowed angles. Choose $\rho$ and $\gamma$ small, then take $L$ large with $M$ fixed.
\end{proof}

\subsection{Assembly of the pieces}
\begin{proof}[Completion of the proof of Theorem~\ref{count}]
By Section~\ref{bracket} it remains to treat $k\ge\sqrt t$. Use the intervals $G$ of Section~\ref{slices}, the parameters of Section~\ref{cuts} and a fixed large $L$ from Lemma~\ref{packet}. Over each interval of $tG$ the domain consists of passages between graphs of slopes $O_G(t^{-1})$. Their widths are bounded above and away from zero.

In each passage mark successive blocks of length $Lw$, where $w$ is the width at the start of the block. Leave gaps of $4h$ between blocks and margins of at least $2h$ at the two ends of the passage, stopping when no further block fits. The total uncovered length per passage is $O_G(th+L)=o(t)$. At both ends of each block enlarge the passage over a collar of half-length $h$ to a rectangle by taking the minimum of the lower wall and the maximum of the upper wall. Insert a vertical cut at its centre.

The collars in a passage are disjoint. The uniform separation of the graphs keeps modifications in different passages apart. Each altered wall follows the new horizontal segment with vertical steps at its ends, preserving the boundary components and their order. The enlarged domain $U$ is Lipschitz. There are $O_G(t)$ collars, each adding $O_G(h^2/t)$ in area. Hence $J=|U|-tA=O_G(h^2)$ and
\begin{equation}\label{area}
 \frac{k^2J+\delta|U|}{tk}
 =O_G\left(\frac{\log^4(tk)}{tk}+\frac{\delta}{k}\right)=o(1).
\end{equation}

All components after cutting are simply connected. Indeed, each passage over a regular interval has a cut for large $t$. The boundary components it joins are the same as those joined by any transverse interval in that passage before enlargement. For each hole, follow a chosen regular line through it upwards from the topmost crossing of the hole to the outer boundary. The successive domain intervals give a chain of edges joining the hole to the exterior, since entry and exit at an intervening hole represent the same complementary component. Thus the complement after cutting is connected in the sphere. The complement of any one remaining component is also connected, since every other component has closure meeting this complement of the cut domain.

Each marked block now forms a separate Jordan domain $P$. By Dirichlet monotonicity, Lemma~\ref{cut} and Tang and Wang \cite[Theorem 1.2]{tw} on all other components,
\begin{equation}\label{sum}
 R_D(k)\ge \sum_P R_P(q)
 -\sum_{\text{cuts}}\lfloor2kb/\pi\rfloor
 -\frac{k^2J+\delta |U|}{4\pi}.
\end{equation}
Here $b$ denotes the width at the respective cut. Dilating $P$ by $1/w$ gives a piece of length $L$ with end widths $1+O_G((L+h)/t)$. The two main walls have slopes $O_G(t^{-1})$, and the collar segments and steps form connectors of total length $O_G(h+h/t)$. Since $qw\to\infty$, Lemma~\ref{packet} gives
\[
 R_P(q)=R_{P/w}(qw)\ge (1/(2\pi)-\eta-o(1))Lwk
\]
for small $\eta>0$. The error is uniform over the blocks, as a sequence of worst blocks still satisfies the lemma. The cost of the two cuts is at most $(4/\pi+o(1))kw$.

The sum of the block lengths is $t\int_G m_e(x)\,dx+o(t)$. Thus \eqref{area} and \eqref{sum} give
\[
 \frac{R_D(k)}{tk}\ge
 \left(\frac1{2\pi}-\eta-\frac4{\pi L}\right)\int_G m_e(x)\,dx-o(1).
\]
We may make $\eta$ arbitrarily small and $L$ arbitrarily large before passing to the limit. By \eqref{bad} and \eqref{perimeter}, letting $\epsilon$ decrease to zero gives $R_D(k)\ge P_{t,e}k/(4\pi)-o(tk)$. This proves \eqref{upper} by \eqref{asym}. The perimeter conclusions now follow from \eqref{asym} and the two counting estimates, since $P_{t,e}$ is comparable to $t$ uniformly in direction.
\end{proof}

\section{The sharp coefficient}\label{sharp}

On $[1,\infty)$ the function $d$ is Weidl's $f_{1/2}$ \cite[(2.1)]{weidl}. In our notation Liu and Zhang \cite[Lemma 3.2]{lz} proved $d(r)>1/3$ for $r\ge1$ by a concavity argument related to that of Jiang and Lin \cite[Lemma 2.1]{jl}. We determine the minimum by estimating the last incomplete interval more closely.

\begin{lemma}\label{minimum}
On $[1,\infty)$ the function $d$ in \eqref{deficit} has its unique minimum at $r_*$, with $d_*:=d(r_*)=\beta_*/4$.
\end{lemma}
\begin{proof}
On each $(n,n+1)$ the derivative
\[
 d'(r)=\frac{\pi}{4}-\sum_{j=1}^n\frac{j^2}{r^2\sqrt{r^2-j^2}}
\]
is increasing. On $(1,2)$ its zero is $r_*$. For the next two intervals tangent lines suffice. Direct substitution gives
\[
 d(1.27)<0.3811,\qquad
 d(2.29)>0.411,\qquad d(3.29)>0.426,
\]
with $|d'|<0.01$ at the last two points. These bounds follow, for instance, using $3.14159<\pi<3.14160$ and rounding each $\sqrt{r^2-j^2}$ outwards to five decimal places by squaring. Hence $d>0.4$ throughout $[2,4]$.

For $r\ge4$ put $n=\lfloor r\rfloor$, $s=r-n$ and $f(x)=\sqrt{1-x^2/r^2}$. The trapezoidal rule for the concave function $f$ on $[0,n]$ gives
\[
 d(r)\ge\tfrac12-\tfrac12 f(n)+\int_n^r f(x)\,dx
 \ge\tfrac12-(\tfrac12-2s/3)f(n).
\]
Indeed for $s>0$ we have $f(x)\ge f(n)\sqrt{(r-x)/s}$ on $[n,r]$. Since $f(n)\le\sqrt{2s/r}$ and $(1/2-2s/3)_+\sqrt s\le1/6$, we get $d(r)\ge 1/2-\sqrt2/(6\sqrt r)>0.382$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Write $W=W_e$ and set
\[
 B_e(k)=\frac{4W}{A}\int_{\mathbb R}\sum_i d(kw_i/\pi)\,dx .
\]
For $k\ge\pi/W$ put $a=w_i/W$. When $kw_i/\pi\ge1$ we have $d(kw_i/\pi)\ge d_*$. Otherwise $d(kw_i/\pi)=kw_i/4\ge\pi a/4$. Since $\pi/4>2d_*$, in both cases
\[
 d(kw_i/\pi)\ge d_*a+d_*a(1-a).
\]
Summing and using $\int\sum_i w_i\,dx=A$ gives
\begin{equation}\label{pointwise}
 B_e(k)\ge\beta_*+\frac{\beta_*}{A}\int\sum_i w_i(1-w_i/W)\,dx.
\end{equation}
At $k=\sqrt{\lambda_j(D)}$ we have $k\ge\pi/W$ by \eqref{poincare} and $j\le N_D(k^2)$. Therefore \eqref{upper} and \eqref{deficit} yield
\[
 \frac{W(|D|k^2-4\pi j)}{|D|k}
 \ge \frac{4\pi W R_D(k)}{tAk}\ge B_e(k)-o(1).
\]
The error is uniform since $W\le\operatorname{diam}\Omega$. This proves \eqref{polya} and the lower bound for the limit in
\begin{equation}\label{optimal}
 \beta_e=\inf_{k\ge\pi/W_e} B_e(k).
\end{equation}

For the reverse bound fix $e$ and $k>\pi/W$. By the definition of essential supremum the first transverse mode contributes on a set of positive measure, so $j=N_D(k^2)=t\Phi_e(k)+o(t)$ is positive for large $t$. Since $\sqrt{\lambda_j(D)}\le k$ and $u-4\pi j/(tAu)$ increases on $u>0$, the normalized coefficient at this index is at most
\[
 W\left(k-\frac{4\pi N_D(k^2)}{tAk}\right)=B_e(k)+o(1).
\]
Take the upper limit and then the infimum over $k>\pi/W$. Continuity of $B_e$ by dominated convergence against $m_e$ includes the endpoint, proving existence and \eqref{optimal}.

Now \eqref{pointwise} implies \eqref{stability}, forcing every positive width to equal $W$ almost everywhere if $\beta_e=\beta_*$. Conversely, for these widths $k=\pi r_*/W$ gives $B_e(k)=\beta_*$. Rectangles in particular attain the limiting constant.
\end{proof}

\end{document}